\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Yin Haining},pdftitle={Nonconvergence and Phase Limits of GreedyBox Sampling}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{proof}[1][Proof]{\par\smallskip\noindent\textit{#1.}\ }
  {\unskip\nobreak\hfill\(\square\)\par\smallskip}
\newcommand{\Leb}{\operatorname{Leb}}

\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\fi
\begin{document}
\begin{center}
{\LARGE\bfseries Nonconvergence and Phase Limits\\of GreedyBox Sampling\par}
\smallskip
Yin Haining\\
{\small Independent Researcher}\\
{\small Contact: \href{https://orcid.org/0009-0002-0767-5417}{ORCID 0009-0002-0767-5417}}\\[0.2em]
3 January 2027
\end{center}

\begin{abstract}
For $p=1$ and Lebesgue measure on $[0,1]$, Gaillard, Gerchinovitz,
and de Montbrun conjectured that the empirical distribution of the points
queried by GreedyBox converges for each fixed nondecreasing input.
We disprove this conjecture for every
nondecreasing $C^1$ input with nonconstant derivative and every
tie-breaking rule: each such run has continuum many distinct weak
subsequential limits. For monotone inputs whose a.e.\ derivative
has positive square-root integral, we identify the regular subsequential
limits by rounding the derivative on a logarithmic scale. These exhaust
all limits when every positive derivative level is null. A weighted
integral over phases recovers the normalized square-root density.
For positive strictly increasing derivatives we give a sharp factor-four
criterion for splitting in complete levels. The resulting weak limits
form a circle of piecewise constant densities, with explicit sharp
distances from uniformity. For $C^1$ inputs with regular plateau
interiors we identify the fixed-scale limits under leftmost ties.
We also construct a smooth input whose derivative is strictly positive
and has level sets of positive measure but empty interior. Even along
the subsequence of leaf counts $t=2^k$, the empirical query measures
fail to converge weakly under every tie-breaking rule.
\end{abstract}

\section{GreedyBox and the convergence question}

Start with query points $0$ and $1$ for a nondecreasing function $f$ on
$[0,1]$. At each step, select one current interval $I=[a,b]$ maximizing
\[
 A(I)=|I|\bigl(f(b)-f(a)\bigr)
\]
and query its midpoint. This is Algorithm~1 of Gaillard, Gerchinovitz,
and de Montbrun~\cite{ggm} for $p=1$ and Lebesgue measure, continued as
the stopping tolerance decreases. With $t$ current intervals (leaves),
let $Q_t$ denote the $t+1$ query points and put
$\mu_t=(t+1)^{-1}\sum_{x\in Q_t}\delta_x$. Throughout, weak convergence
of measures is tested against continuous functions on $[0,1]$.
The conjecture in~\cite[Section~6, p.~25]{ggm} asserts that for each fixed nondecreasing input the empirical
distribution has a limit, with density roughly proportional to $\sqrt{f'}$.

The midpoint area rule goes back to Novak's adaptive quadrature
method~\cite[Section~3.2]{novak}. There is an earlier example of what can
go wrong when ties occur. For $f(x)=x$, the area rule selects a longest
interval. A longest interval midpoint is a farthest point from the
existing query set. Thus the left-to-right greedy best-packing sequence
on $[0,1]$ in López García and Saff~\cite[Proposition~2.13]{lgs}
is a legal run of GreedyBox. Its half-completed layers favor the left
half and its completed layers give uniform grids. Classical Kakutani
refinement operates in stages, splitting all longest intervals at a
stage~\cite{kakutani,ah}. The observations at individual queries
within a stage are central here. Vol\v ci\v c~\cite{volcic} distinguishes
orderings of dyadic refinements. Brancolini, Buttazzo, Santambrogio and
Stepanov~\cite[Theorem 4.9]{facility} exhibit infinitely many weak limits
in a sequential location model with different initial and boundary
placements. Here the nonconstant derivative supplies both the local
priority and the phase-dependent density for the original midpoint rule.

\begin{theorem}[Continuum many weak limits]\label{thm:fail}
Suppose $f\in C^1[0,1]$ is nondecreasing and $f'$ is nonconstant.
For every tie rule, the set of weak subsequential limits of $(\mu_t)$
has the cardinality of the continuum. In particular, the conclusion holds for
$f(x)=(2x+x^2)/3$, for which every maximizing interval is unique.
\end{theorem}

The area-threshold law of Section~\ref{sec:phase} proves the general
assertion. Section~\ref{sec:strict} gives all the limits of the
quadratic example, along with a sharp criterion for its ordering.

\paragraph{Connection with the original stopping rule.}
Assume $f$ is nonconstant. Child areas sum to half the parent area,
so the certificate $E_t=\sum_{I\text{ leaf}}A(I)$ decreases strictly
at each step. Write $M_t$ for the largest current area. Each positive
area threshold is exceeded by finitely many nodes of the dyadic tree,
because $A(I)\le |I|(f(1)-f(0))$. Child areas are at most half the
parent area, so selected areas are nonincreasing and $M_t\to0$.
For each $\delta>0$, the leaves of width at most $\delta$ contribute
at most $\delta(f(1)-f(0))$ to $E_t$. There are at most $1/\delta$
other leaves, which contribute at most $M_t/\delta$. It follows
that $E_t\to0$. For a fixed run and $t\ge2$, choosing a tolerance strictly
between $E_t$ and $E_{t-1}$ realizes the stage with $t$ leaves.

\section{Area thresholds and weak limits}\label{sec:phase}

Let $f$ now be any nondecreasing function with $g=f'$ almost everywhere
and $\int_0^1\sqrt g\,dx>0$. In particular this includes every
nonconstant, nondecreasing $C^1$ function. Given $\lambda>0$, set
\begin{equation}\label{eq:weight}
 w_\lambda(x)=
 \begin{cases}
   2^{\lceil\log_4(g(x)/\lambda)\rceil}, & g(x)>0,\\
   0, & g(x)=0,
 \end{cases}
 \qquad Z(\lambda)=\int_0^1 w_\lambda(x)\,dx .
\end{equation}
Call $\lambda$ regular if $\Leb\{g=\lambda 4^m\}=0$ for every
$m\in\mathbb Z$. For every $\lambda>0$ define $\nu_\lambda=w_\lambda\,dx/Z(\lambda)$.
We have $w_{4\lambda}=w_\lambda/2$, so $\nu_{4\lambda}=\nu_\lambda$.

\begin{theorem}[Phase limits]\label{thm:phase}
For each regular $\lambda$, let $T_k$ be the first leaf count at
which the maximum area is at most $\lambda4^{-k}$. Then
\[
 T_k/2^k\longrightarrow Z(\lambda)
 \qquad\text{and}\qquad
 \mu_{T_k}\Rightarrow\nu_\lambda.
\]
If $M_{t_j}=\lambda_j4^{-k_j}$ with $k_j\in\mathbb Z$, $t_j\to\infty$ and
$\lambda_j\to\lambda>0$ regular, then $\mu_{t_j}\Rightarrow\nu_\lambda$.
In particular, if every positive level set of $g$ has measure zero,
the set of all weak subsequential limits is
$\{\nu_\lambda:1\le\lambda\le4\}$.
\end{theorem}

\begin{proof}
For an interval $I=[a,b]$ let $g_I=(f(b)-f(a))/|I|$, the
secant slope. For the leaf at $x$ with depth $d_j(x)$ and parent
$P$, the two situations in the theorem both give
\begin{equation}\label{eq:depth}
 4^{-d_j(x)}g_I\le \lambda_j4^{-k_j}
 \le 4^{-(d_j(x)-1)}g_P.
\end{equation}
At a first threshold crossing the second inequality is strict.
For an arbitrary stage it follows because previously split areas
are at least the current maximum. The root has already been split
for all sufficiently large $j$. We disregard dyadic endpoints
throughout the argument with leaf depths.

At any differentiability point, secant slopes along shrinking
dyadic intervals containing the point tend to $g(x)$.
If $g(x)>0$, every interval containing $x$ in its interior has
positive increment, so the leaf depth tends to infinity as the
maximum tends to zero. By \eqref{eq:depth},
\[
 \log_4(g_I/\lambda_j)\le d_j(x)-k_j
 \le 1+\log_4(g_P/\lambda_j).
\]
At a regular phase and almost every such point, the two bounds tend
to two numbers a unit apart with exactly one integer between
them. Thus $2^{d_j(x)-k_j}\to w_\lambda(x)$. If $g(x)=0$ and
depth stays bounded, the scaled density tends to zero because
$k_j\to\infty$. If depth grows, then $g_P\to0$ and the parent bound
$2^{d_j(x)-k_j}\le 2\sqrt{g_P/\lambda_j}$ again gives convergence
to zero.

For domination, let $G(x)$ be the supremum of the secant slopes
over the dyadic intervals containing $x$. The maximal intervals
whose slopes exceed $u>0$ have disjoint interiors. Their increments
sum to at most $V=f(1)-f(0)$, even when $f$ has jumps. Consequently
$\Leb\{G>u\}\le \min(1,V/u)$ and $\sqrt G$ is integrable.
The parent bound is therefore integrably dominated, since the
$\lambda_j$ stay bounded away from zero. Dominated convergence gives
\[
 \int_0^1 h(x)2^{d_j(x)-k_j}\,dx \longrightarrow
 \int_0^1 h(x)w_\lambda(x)\,dx
\]
for bounded continuous $h$. With $h=1$ this gives the count of
leaves divided by $2^{k_j}$.

The density $2^{d_j(x)}$ assigns mass one to each leaf. Its
normalized integral differs from the equally weighted average over
left endpoints by at most $\omega_h(\delta)+2\|h\|_\infty/(\delta t_j)$,
where $\omega_h$ is the continuity modulus of $h$. This follows by
separating the leaves of width at most $\delta$ from the at most
$1/\delta$ longer leaves. Adding the endpoint $1$ and normalizing
by $t_j+1$ perturbs the average by at most $2\|h\|_\infty/(t_j+1)$.
Since $Z(\lambda)>0$, the asserted weak convergence follows.

For the characterization, represent each $M_{t_j}$ as
$\lambda_j4^{-k_j}$ with $1\le\lambda_j<4$ and extract a
convergent subsequence of phases. All limit phases are regular
under the level-set assumption, so any weak limit has the stated
form. The threshold construction attains every listed limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fail}]
The derivative $g$ is continuous, nonnegative, and has nondegenerate
range. Positive-measure level sets give at most countably many
exceptional phases, even after multiplying the corresponding levels
by all powers of four. Choose an interval $(a,b)$ in the interior of
the range with $0<a<b<4a$. It contains continuum many regular phases.
For any two of these, $s<r$, each of $g^{-1}((s,r))$ and
$g^{-1}((r,b))$ is nonempty and relatively open in $[0,1]$, hence has
positive measure. On these sets $w_s/w_r$ is respectively $2$ and $1$,
so $\nu_s\ne\nu_r$. By Theorem~\ref{thm:phase} every one of these
measures occurs along a subsequence of the same run. Conversely a
subsequence is specified by a subset of the natural numbers and has
at most one weak limit. This gives the matching upper bound.
\end{proof}

For affine $f$ of strictly positive slope, every level is completed
before the next and all the choices within a level are tied.
Leftmost first gives a limiting half-level first moment of $5/12$
and a completed-level first moment of $1/2$.
The binary van der Corput order gives another legal run, in which
the full sequence converges to $dx$. To see this, order the $2^k$
intervals at depth $k$ by reversing the $k$ bits of the successive
indices. In any prefix of that order, the number of new points
in a fixed dyadic cell of depth $r\le k$ differs from its uniform
share by at most one, by counting a residue class modulo $2^r$.
The starting grid has bounded counting error in the cell as well.
Approximating continuous test functions by dyadic step functions
proves the assertion.

\section{A sharp layer criterion and the complete limit family}\label{sec:strict}
The quadratic is one member of a class for which the limits can be
written without an implicit phase parameter. Say the run exhausts its
levels in order if every cell of depth $j$ is split before any cell of
depth $j+1$, for every $j\ge0$.

\begin{theorem}[Strict ordering and the partial-layer laws]\label{thm:strict}
Let $f\in C^1[0,1]$ with $g=f'$ positive and strictly increasing.
Write $m=g(0)$, $M=g(1)$. The run exhausts its levels in order if and
only if $M\le4m$. Under this condition every choice is unique, and each
level is split from right to left. The set of weak subsequential limits is
\[
 \left\{\eta_\theta:\ 0\le\theta\le1\right\},\qquad
 d\eta_\theta=\frac{1+\mathbf1_{[1-\theta,1]}}{1+\theta}\,dx .
\]
It is homeomorphic to a circle in both the weak and total variation
topologies on the limiting laws.
\end{theorem}

\begin{proof}
A cell of width $h$ has area $h^2$ times its average derivative. At
fixed depth these averages increase strictly from left to right. Each
average is strictly between $m$ and $M$. If $M\le4m$, even the largest
child area is strictly smaller than every area of the parent generation,
including at $M=4m$. Induction proves sufficiency. For necessity assume
that all levels are exhausted in order, and consider the completed grid
of size $N=2^j$. Its rightmost cell splits first. The ratio of its
rightmost child's area to that of the still unsplit leftmost grid cell is
\[
 \frac{\overline g_{[1-1/(2N),1]}}{4\overline g_{[0,1/N]}}
 \longrightarrow \frac M{4m},
\]
where a bar denotes the interval average. For $M>4m$ the child would
have to be selected before that leftmost cell for all sufficiently large
$j$, contradicting the assumed order.

At $N+k$ leaves, $0\le k<N$, the queries are the complete grid and the
$k$ rightmost midpoints. For a continuous test function $h$,
\[
 \int h\,d\mu_{N+k}
 =\frac{N^{-1}\sum_{i=0}^{N}h(i/N)
       +N^{-1}\sum_{i=N-k}^{N-1}h((i+1/2)/N)}
       {1+1/N+k/N}.
\]
The second sum differs from $\int_{1-k/N}^{1}h$ by at most
$(k/N)\omega_h(1/N)$, where $\omega_h$ is the modulus of continuity.
Thus $k/N\to\theta$ gives $\mu_{N+k}\Rightarrow\eta_\theta$.
Compactness of $[0,1]$ supplies a convergent parameter subsequence for
every sequence of counts, and choosing $k=\min\{N-1,\lfloor\theta N\rfloor\}$
realizes every $\theta$.

The densities vary continuously in $L^1$: as the parameter moves,
the indicator changes on a set of length equal to the parameter change
and the scalar factor is continuous. Both endpoints give Lebesgue
measure. Each interior density has a unique essential jump at
$1-\theta$, so it identifies $\theta$ and differs from the endpoint
law. The induced map from $[0,1]$ with its endpoints identified is a
continuous bijection from a compact circle to a Hausdorff image, for
either topology. Its inverse is therefore continuous.
\end{proof}

\begin{proposition}[Distances from uniformity]\label{prop:distance}
Let $U$ denote uniform probability on $[0,1]$. For the limiting laws of
Theorem~\ref{thm:strict}, put $D(\theta)=\theta(1-\theta)/(1+\theta)$.
Then
\[
 d_{\rm TV}(\eta_\theta,U)=d_{\rm K}(\eta_\theta,U)=D(\theta),\qquad
 W_1(\eta_\theta,U)=\int x\,d\eta_\theta-\tfrac12=\tfrac12 D(\theta).
\]
The unique maximizing parameter is $\sqrt2-1$, at which
$D=3-2\sqrt2$.
\end{proposition}
\begin{proof}
Use $d_{\rm TV}(P,Q)=\sup_A|P(A)-Q(A)|$ and the Kolmogorov distance
$d_{\rm K}$, the supremum of absolute cumulative distribution differences.
The positive density excess lies on $[1-\theta,1]$ and integrates to
$D$. The gap $x-\eta_\theta([0,x])$ is a nonnegative tent with maximum
$D$ at $1-\theta$. Its integral is $D/2$, giving the mean difference
and, by the one-dimensional formula for Wasserstein distance, $W_1$
for cost $|x-y|$. These statements also hold at the endpoints.
The derivative $D'=(1-2\theta-\theta^2)/(1+\theta)^2$ changes sign
only at $\sqrt2-1$ on $(0,1)$. For a finite query set $Q_t$,
$\mu_t(Q_t)=1$ and $U(Q_t)=0$, so $d_{\rm TV}(\mu_t,U)=1$ at every
finite stage. The distance formula concerns the weak limiting laws.
\end{proof}

For $f(x)=(2x+x^2)/3$ we have $m=2/3$ and $M=4/3$. A completed
level gives $U$. At a half-completed level, $\eta_{1/2}$ has densities
$2/3$ and $4/3$ on the left and right halves, with mean $7/12$.
More generally, among strictly increasing positive derivatives,
$g(x)=1+3x$ realizes the threshold equality, and $g(x)=1+4x$ gives
a reversed endpoint comparison already at $N=16$. A common rescaling
of $g$ places the primitive in $[0,1]$ without changing any choices.

\section{Fixed multiples of powers of two}\label{sec:fixed}

\begin{theorem}[Regular phase at a prescribed leaf count]\label{thm:count}
Suppose $t_k/2^k\to\alpha>0$. If there exists a regular phase
$\lambda$ with $Z(\lambda)=\alpha$, then $\mu_{t_k}\Rightarrow
\nu_\lambda$, for every tie rule. Such a phase exists for every
$\alpha>0$ if every positive level set of $g$ has measure zero.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:phase} gives $T_k/2^k\to\alpha$, hence
$|t_k-T_k|=o(2^k)$. Both counts are taken along the same run, so the query
sets are nested. For bounded $h$,
subtracting the common part of the two averages bounds their
difference by $2\|h\|_\infty |t_k-T_k|/(\max(t_k,T_k)+1)$.
For the existence assertion, $Z$ is nonincreasing, and it is
continuous at every regular phase by dominated convergence.
The bounds $\sqrt{g/\lambda}\le w_\lambda\le2\sqrt{g/\lambda}$
show $Z(\lambda)\to\infty$ as $\lambda\downarrow0$ and
$Z(\lambda)\to0$ as $\lambda\to\infty$. Equal values of $Z$
at two phases imply equality almost everywhere of their weights
by the pointwise ordering.
\end{proof}

In particular $t_k=2^k$ converges under the level-set assumption.
Using $2^k$ query points instead of $2^k$ leaves changes the
empirical average by a vanishing amount.

\subsection{Plateaus and the leftmost rule}

In this subsection assume explicitly that $f\in C^1[0,1]$ is nondecreasing,
that $g=f'$ everywhere, and that $\int_0^1\sqrt g\,dx>0$.
Define $B_\lambda=\bigcup_{m\in\mathbb Z}\{g=\lambda4^m\}$ and
$W_\lambda=w_\lambda\mathbf{1}_{B_\lambda}$. Write
$Z_-(\lambda)=Z(\lambda)$ and
$Z_+(\lambda)=Z_-(\lambda)+\int_0^1 W_\lambda\,dx$.
Pointwise right and left limits in \eqref{eq:weight}, followed
by dominated convergence, show that $Z_-$ is right continuous and
has left limit $Z_+$. The bounds used above show that for every
$\alpha>0$ there is a $\lambda>0$ with
$Z_-(\lambda)\le\alpha\le Z_+(\lambda)$.

\begin{theorem}[Plateaus with leftmost tie breaking]\label{thm:plateau}
Let $f\in C^1[0,1]$ be nondecreasing, $g=f'$ everywhere, and
$\int_0^1\sqrt{g}\,dx>0$. Let $t_k/2^k\to\alpha>0$ and take such a $\lambda$.
Assume that each level set $\{g=\lambda4^m\}$ is covered by its
interior up to a null set. For the leftmost tie rule,
\[
 \mu_{t_k}\Rightarrow
 \frac{w_\lambda+W_\lambda\mathbf{1}_{[0,z)}}{\alpha}\,dx,
 \qquad
 \int_0^z W_\lambda(x)\,dx=\alpha-Z_-(\lambda).
\]
Any choice of $z$ satisfying the integral equation gives the same
density almost everywhere.
\end{theorem}

\begin{proof}
Let $T_k^-$ and $T_k^+$ denote the stages immediately after all
nodes of area strictly greater than $s_k=\lambda4^{-k}$ and
of area at least $s_k$, respectively, have been split. An
area-$s_k$ node has no ancestor or child of that area, so these
nodes form a single batch of leaves split between the two stages.
Away from $B_\lambda$, the depth argument of
Theorem~\ref{thm:phase} gives $2^k$-scaled density $w_\lambda$
at both stages, with the zero-level case as in that proof.
At an interior point of a level set $\{g=\lambda4^m\}$,
for large $k$ the depth-$k+m$ interval containing the point is
contained in the plateau. Its area is exactly $s_k$ and its
ancestors have larger area. It is a leaf at $T_k^-$ and has been
split at $T_k^+$. Thus the respective scaled densities converge
to $w_\lambda$ and $w_\lambda+W_\lambda$. The bound by
$2\sqrt{\|g\|_\infty/\lambda}$ and the hypothesis on the level
sets give $T_k^\pm/2^k\to Z_\pm(\lambda)$. If $\alpha$ is an
endpoint, the nested-set estimate of Theorem~\ref{thm:count}
applies using the corresponding stage.

In the interior case, the extra points are the first $t_k-T_k^-$
midpoints of the batch in increasing spatial order. The batch
midpoint counting measure divided by $2^k$ converges weakly to
$W_\lambda\,dx$: use the density $2^{d-k}$ on each batch leaf,
zero elsewhere, and replace the integral over each such leaf by
its midpoint value. The number of leaves of width above
$\delta$ is at most $1/\delta$, and the scaled count of the
others stays bounded, so the same continuity-modulus estimate
applies. The batch density tends to $W_\lambda$
almost everywhere by the preceding depth calculation. At a zero
of $g$ its scaled density tends to zero even if batch membership
does not stabilize.

Along any subsequence, extract a further subsequence on which the
last included midpoint tends to $z$. Since $W_\lambda\,dx$ has
no atoms, weak convergence of the batch measures gives convergence
of the truncated batch to $W_\lambda\mathbf{1}_{[0,z)}dx$.
Its mass is $\alpha-Z_-(\lambda)$. The cumulative integral is
continuous and any two valid truncation points enclose zero mass.
Combining with the original query points at $T_k^-$ and dividing
by $(t_k+1)/2^k$ gives the formula on the full subsequence.
\end{proof}

The differentiability hypothesis has a specific use. On an open
interval of constant derivative, the increment equals the height times
the width. A monotone function can contain a singular increment even
when its a.e.\ derivative has a continuous representative. For example,
enumerate the nondyadic rationals $q_n$ in the open right half of the interval
and add $\sum_{n\ge1}2^{-n}\mathbf1_{[q_n,1]}$ to $x$.
The a.e.\ derivative is one, but every grid cell in the right half has
strictly larger area than a cell of equal width in the left half.
Let $T_k$ be the first count with maximum area at most $4^{-k}$.
The left half then consists of depth-$k$ leaves. In the right half,
every depth-$k$ area is strictly above threshold. At almost every point
there, differentiability with derivative one implies that the secant
slope of its depth-$(k+1)$ cell tends to one. Its area is therefore
below threshold for all sufficiently large $k$, and its depth at $T_k$
is exactly $k+1$. As in Theorem~\ref{thm:phase}, the scaled leaf density
$2^{d-k}$ is bounded by $2\sqrt G$, which is integrable. Integration gives
$T_k/2^k\to 1/2+2(1/2)=3/2$. The left-half query mass thus tends to
$1/3$ at $T_k$, and also at $3\cdot2^{k-1}$ by the nested-set estimate
in the same run. Substituting the a.e.\ derivative into the plateau
formula at $\lambda=1$, $\alpha=3/2$ would give left-half mass $2/3$.
Rescaling the example to $[0,1]$ leaves its order unchanged.

\begin{proposition}[Tie dependence at powers of two]\label{prop:tie}
There is a nondecreasing $C^1$ function with strictly positive
derivative and a fixed deterministic tie rule for which
$(\mu_{2^k})$ does not converge.
\end{proposition}

\begin{proof}
Take $g=1$ on $[0,1/4]$, $g(x)=1+12(x-1/4)$ on $[1/4,1/2]$,
and $g=4$ on $[1/2,1]$. These pieces agree at both joins. Integrate $g$ and
divide by its integral if the range $[0,1]$ is required.
For the unscaled function, set $s_k=4\cdot4^{-k}$, $k\ge3$.
The first stage with maximum at most $s_k$ has leaves of depth
$k-1$ on the left quarter and depth $k$ elsewhere. The endpoints
of the three regions are dyadic. In the middle region the
depth-$k$ areas are below $s_k$, and the parents have area above
$s_k$ because their average slope exceeds $1$. In each outer
region the listed leaves have area $s_k$. Any shallower ancestor
straddling a region boundary also has area above $s_k$ by the
lower slope bound. Thus $T_k^-=(7/8)2^k$.

Reaching $2^k$ leaves requires $2^{k-3}$ more splits. Choosing the
leftmost tied leaf each time splits exactly the left quarter,
giving the uniform grid. Choosing the rightmost splits the
leaves in $[7/8,1]$. The corresponding limiting density is
$1/2$ on $[0,1/4)$, $1$ on $[1/4,7/8)$, and $2$ on $[7/8,1]$,
with mean $77/128$. For every split, use the leftmost rule if the
smallest power $2^k$ strictly larger than the current leaf count
has even $k$, and the rightmost rule if $k$ is odd. Every split
with pre-split leaf count $T_k^-\le t\le 2^k-1$ thus uses the same
direction, including the split that produces $2^k$ leaves. The two limits
therefore occur in a single deterministic run.
\end{proof}

\subsection{Positive-measure level sets with empty interior}

\begin{theorem}[Dyadic nonconvergence under every tie-breaking rule]\label{thm:rough-level}
\leavevmode\newline
There is an $f\in C^\infty[0,1]$ with $f(0)=0$, $f(1)=1$, and $f'>0$
such that $(\mu_{2^k})$ has at least two weak subsequential limits under
every tie rule. The same two sequences of exponents separate the query
masses of the left quarter for every run.
\end{theorem}

\begin{proof}
Write $L=[0,1/4]$, $M=[1/4,1/2]$, and $R=[1/2,1]$. Choose a smooth
$g_0$ equal to 1 on $L$ and 4 on $R$, increasing strictly between them.
For instance, integrate a smooth bump positive on the interior of $M$
and flat at its endpoints, and scale the change to 3.
We construct smooth perturbations $b_j$ and strictly increasing integers
$k_j\ge3$, starting with $j=1$. Choose $k_j$ so that all endpoints of
the open intervals used in earlier rounds lie on the depth-$(k_j-1)$ grid.
Use depth $k_j-1$ cells on $L$ and depth $k_j$ cells on $R$. Call a cell
good if its interior meets no earlier open interval. In each good cell
place an open dyadic subinterval strictly inside the cell. Choose them
so that their total length on each side in round $j$ is less than
$0.01\,2^{-j}$. On each subinterval use a smooth bump, positive throughout
its interior and zero outside. In odd rounds give these bumps a positive
sign on $L$ and a negative sign on $R$. In even rounds reverse both signs.

Let $b_j$ be the signed sum in round $j$, and let $m_j$ be the least
absolute value of its averages over that round's good cells. Good cells
exist on both sides: alignment makes every bad cell interior part of
an earlier interval, whose total length on each side is below $0.01$.
There are finitely many good cells, so $m_j>0$. Scale the entire round
by a positive factor before recording $m_j$, small enough that
\[
 \|b_j\|_{C^j}\le 0.01\,2^{-j},\qquad
 \|b_j\|_\infty\le 2^{-(j-i+1)}m_i\quad(1\le i<j).
\]
These constraints use only previously recorded minima. Thus
$g=g_0+\sum_j b_j$ converges in every $C^q$ norm, with
$0.99\le g\le4.01$ and $g\le1.01$ on $L$. In a good cell of round
$i$ the earlier perturbations vanish and the tail changes its average
by at most $m_i/2$. The sign of the change from $g_0$ on average
is therefore precisely the sign prescribed in round $i$.
The open subintervals are pairwise disjoint across all rounds, and on
each one its signed bump is strictly nonzero. Thus on $L$ and $R$ the
respective values 1 and 4 persist exactly outside those subintervals.
Every $b_j$ vanishes on $M$, so $1<g=g_0<4$ in its interior.
Each of these level sets has positive measure and empty interior:
if it contained an open interval, a sufficiently fine good cell inside
that interval would receive a bump. Define $f(x)=\int_0^xg/\int_0^1g$.
We compute areas before normalization, which multiplies all of them by
the same positive factor.

Fix a round, write $k=k_j$, $N=2^k$, and use the threshold $s=4/N^2$.
Let $P$ be the partition into the above cells on $L,R$ and depth-$k$
cells on $M$. It has $N/8+N/4+N/2=7N/8$ leaves. Every parent of a
cell of $P$ has area greater than $s$. For an $L$ parent the lower bound
is $16(0.99)/N^2$, including the parent crossing $1/4$ when $k=3$.
An $M$ or $R$ parent stays in its region, has width $2/N$, and has
average strictly above 1. Every $M$ cell of $P$ has area below $s$.
The children of the $L$ and $R$ cells have areas at most $1.01/N^2$
and $4.01/(4N^2)$, respectively, both strictly below $s$.

Let $T$ be the first count with maximum area at most $s$ in the chosen
run. Areas decrease along every branch, so an unformed node of area
above $s$ has a current leaf ancestor of area above $s$. The nodes split
by $T$ are consequently exactly the internal nodes of $P$ and the cells
of $P$ of area above $s$. This counts the tree even when some cells of
$P$ split before others have formed. Alignment and the length budgets
give fewer than $0.005N$ bad cells on $L$ and $0.01N$ on $R$.
For a good $L$ cell, being above threshold means its average exceeds 1.
For a good $R$ cell the corresponding cutoff is 4.

Let $n_u=\#(Q_u\cap[0,1/4))$, which increases weakly with $u$.
In an even round more than $0.49N$ good $R$ cells exceed $s$, so
$T>7N/8+0.49N>N$. All good $L$ cells are below $s$. Counting the left
endpoints of the $L$ leaves at $T$ gives $n_N\le n_T\le0.13N$.
In an odd round, all good $L$ cells exceed $s$. If $N\ge T$, their
children already give $n_N\ge n_T\ge2(N/8-0.005N)=0.24N$.
If $N<T$, all $N-1$ completed splits have area above $s$.
Each child of an $M$ cell of $P$ has at most half its parent's area,
hence area below $s/2$. The child bounds on $L$ and $R$ are also below
$s$. Since areas decrease down each branch, no proper descendant of
a cell of $P$ can split before the count reaches $T$.
At most $7N/8-1$ of these are internal to $P$, so at least $N/8$
cells of $P$ have split. None are $M$ cells or good $R$ cells.
At least $N/8-0.01N$ are $L$ cells, and their children are distinct
leaves, giving $n_N\ge0.23N$. These bounds hold within each single run.

Finally set $a=0.99$, $b=4.01$. With $u\ge2$ leaves the maximum area
is at least $a/u^2$, since some leaf has width at least $1/u$.
The parent of any leaf of width $h$ had area at most $4bh^2$ and was a
maximizer when split. The maximum is nonincreasing, so $h\ge c/u$ for
$c=\sqrt{a/b}/2$. A relative open interval of length $\delta$ thus
contains at most $1+\delta u/c$ queries. By the open-set inequality
every weak limit assigns such an interval at most $\delta/c$ and has no
atoms. In particular $L$ is a continuity set. Adding its right endpoint
changes $n_N$ by at most one. Any weak limit along the even rounds has
$L$-mass at most $0.13$, and any along the odd rounds has $L$-mass at
least $0.23$. Both kinds of limits exist by compactness.
\end{proof}

\section{The square-root density as a phase average}

Put $S=\int_0^1\sqrt g\,dx$. Formula \eqref{eq:weight} gives
$\tfrac12\le (w_\lambda/Z(\lambda))/(\sqrt g/S)\le 2$
on $\{g>0\}$. For a fixed $x$ with $g(x)>0$, write
$u=\log_4(g(x)/\lambda)$. Then
$\sqrt{\lambda}\,w_\lambda(x)=\sqrt{g(x)}\,2^{\lceil u\rceil-u}$.
Integration over a full logarithmic period yields
\[
 \int_1^4 \sqrt{\lambda}\,w_\lambda(x)\frac{d\lambda}{\lambda}
 =\sqrt{g(x)}\,\log(4)\int_0^1 2^{1-r}\,dr=2\sqrt{g(x)} .
\]
The identity also holds at $g=0$. Integrating against test
functions and using the total mass gives the probability measure
identity
\[
 \frac{1}{2S}\int_1^4 \nu_\lambda
      \sqrt{\lambda}\,Z(\lambda)\frac{d\lambda}{\lambda}
 =\frac{\sqrt g\,dx}{S}.
\]
The identity describes a specific mixture over threshold phases.
Theorem~\ref{thm:plateau} gives fixed-multiple limits under leftmost ties
for level sets covered almost everywhere by their interiors.
Theorem~\ref{thm:rough-level} shows that convergence at a fixed multiple
can fail for other level sets even under every tie rule. Describing all
subsequential limits for such level sets remains open. The proof of
Theorem~\ref{thm:phase} also leaves open the behavior for monotone
inputs with $f'=0$ almost everywhere.

\section*{Computational checks}

The companion script \texttt{verify.py} uses integer priorities
and exact rational averages to check the quadratic and plateau
examples. For the quadratic it verifies uniqueness at all 1,535
splits leading to 1,536 leaves. For the alternating plateau example
it checks counts and first moments through 2,048 leaves. The script
\texttt{check\_layer\_threshold.py} uses rational arithmetic for
$f_c(x)=x+cx^2$ up to a common positive rescaling. At $c=3/2$ no split
violates the unique layer order through 4,095 splits. At $c=8/5$ the
first crossing occurs on split 127, with priority ratio $335/328$ to
the waiting leftmost cell. At $c=2$ it occurs on split 31, with ratio
$79/72$.

\section*{Acknowledgment and license}
This work was carried out using OpenAI Codex on Pangpang Research, an AI4Science platform developed by the author. Codex helped derive the mathematical results, draft the manuscript, check citations against their sources, and write the code used to reproduce the finite examples.

\smallskip\noindent
This manuscript is licensed under the
\href{https://creativecommons.org/licenses/by-sa/4.0/}{Creative Commons Attribution-ShareAlike 4.0 International License (CC BY-SA 4.0)}.

\end{document}